\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Cumulative Growth of Polynomials with Unimodular Zeros},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\T}{\mathbb T}
\newcommand{\RZ}{\mathbb R/\mathbb Z}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\dd}{\,\mathrm d}
\title{Cumulative Growth of Polynomials with Unimodular Zeros}
\author{Samuel Korsky}
\date{November 29, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent Let $(x_j)_{j\ge1}$ be a sequence on the unit circle, and let $M_n$ be the maximum of $\prod_{j=1}^n|z-x_j|$ over $|z|=1$. We prove that $\prod_{n=1}^N M_n^2\ge (N+1)!$ for every $N$, so $\sum_{n=1}^N M_n\gg N^{3/2}$ for every sequence. We also construct a single sequence of distinct roots of unity for which $M_n\le n^{1/2+o(1)}$. Thus $3/2$ is the smallest possible exponent for the sum, answering a question of Erd\H{o}s recorded by Hayman.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $x_1,x_2,\ldots$ lie on the unit circle $\T$, with repetitions allowed. Set $p_0=M_0=1$ and write
\[
 p_n(z)=\prod_{j=1}^n(z-x_j),\qquad M_n=\max_{z\in\T}|p_n(z)|,\qquad S_N=\sum_{n=1}^N M_n.
\]
For a single degree $n$, taking the $n$th roots of unity gives $p_n(z)=z^n-1$ and $M_n=2$. When the zeros form a single sequence, Erd\H{o}s asked whether $S_N>N^{1+c}$ for some absolute $c>0$ and all sufficiently large $N$. This is the third question in Problem~4.1 of Hayman~\cite{hayman}. Erd\H{o}s offered \$100 for its solution~\cite[Problem~23]{erdos97}. See also Problem~119 in Bloom's collection~\cite{bloom119}.

\begin{theorem}\label{thm:lower}
For every sequence $(x_j)_{j\ge1}$ in $\T$ and every $N\ge1$, one has
\[
 \prod_{n=1}^N M_n^2\ge (N+1)!,\qquad S_N\ge N\bigl((N+1)!\bigr)^{1/(2N)}=\bigl(e^{-1/2}+o(1)\bigr)N^{3/2}.
\]
\end{theorem}

Thus every fixed $0<c<1/2$ works in Erd\H{o}s's question. Our second theorem attains the cumulative exponent $3/2$ with a single sequence.

\begin{theorem}\label{thm:upper}
There is an explicitly defined sequence of distinct roots of unity and an absolute constant $C>0$ such that, for every $n\ge3$,
\[
 M_n\le\sqrt n\,\exp\!\left(C\frac{\log n}{\log\log n}\right)=n^{1/2+o(1)}.
\]
In particular, $S_N\le N^{3/2+o(1)}$.
\end{theorem}

Erd\H{o}s also asked whether $(M_n)$ must be unbounded and whether $M_n>n^c$ infinitely often for some absolute $c>0$. Wagner~\cite{wagner} answered the first question, and Beck~\cite{beck} proved that $\max_{n\le N}M_n>N^c$ for some absolute $c>0$ and all sufficiently large $N$. Theorem~\ref{thm:lower} gives $\prod_{n=1}^N(M_n/\sqrt n)^2\ge N+1$, so every sequence has $M_n>\sqrt n$ infinitely often.

A Leja sequence chooses $x_{n+1}$ to maximize $|p_n|$ on $\T$. For this greedy order, Calvi and Phung Van Manh~\cite{calvi} give $M_n=2^{s_2(n)}$, where $s_2(n)$ counts the ones in the binary expansion of $n$. Hence $\sum_{n=0}^{2^m-1}M_n=(1+2)^m$, giving the cumulative exponent $\log_2 3 \approx 1.585$. Linden~\cite{linden} constructed a sequence with $M_n\ll n^{1-\delta}$ for some $\delta>0$.

The lower bound follows from Hadamard's inequality applied in a basis adapted to the successive zeros. For the upper bound, let $F_k$ be the $k$th Fibonacci number. In Section~\ref{sec:fibonacci} we choose $F_k$ initial zeros so that adjoining the first $h$ vertices of a regular $F_k$-gon in Fibonacci order gives a polynomial of norm $O(\sqrt{F_k})$, uniformly in $h$. Section~\ref{sec:upper} uses complete sets of $F_k$th roots to combine these finite lists into one sequence.

\section{The determinant lower bound}
\label{sec:lower}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Fix $N\ge1$ and give $\T$ its normalized arc measure. For $1\le k\le N$, define
\[
 h_k(z)=\frac{1}{N-k+2}\sum_{\nu=0}^{N-k+1}(\overline{x_k}z)^\nu,\qquad b_k(z)=p_{k-1}(z)h_k(z).
\]
Then $h_k(x_k)=1$ and, by orthogonality of the monomials, $\norm{h_k}_2=(N-k+2)^{-1/2}$.

Write $p_0,\ldots,p_N$ as columns of coefficients in the basis $1,z,\ldots,z^N$. Since $p_j$ is monic of degree $j$, the resulting matrix is triangular with determinant one. For each $k$, expand $h_k$ in the basis $1,p_k/p_{k-1},\ldots,p_N/p_{k-1}$. These polynomials form a basis because they are monic, one of each degree from $0$ to $N-k+1$. Each nonconstant basis element contains the factor $z-x_k$, so evaluating the expansion at $x_k$ shows that the coefficient of $1$ is $h_k(x_k)=1$. Multiplying the expansion by $p_{k-1}$ gives $b_k=p_{k-1}+\sum_{j=k}^N c_{k,j}p_j$. Now replace $p_{k-1}$ by $b_k$ in order from left to right. Each replacement adds a linear combination of later columns to the current column and therefore preserves the determinant. Thus the matrix with columns $b_1,\ldots,b_N,p_N$ has determinant one.

By Parseval's identity the Euclidean norm of each coefficient vector equals the $L^2(\T)$ norm of its polynomial. Hadamard's determinant inequality now gives
\[
 1\le\norm{p_N}_2\prod_{k=1}^N\norm{b_k}_2\le M_N\prod_{k=1}^N\frac{M_{k-1}}{\sqrt{N-k+2}}=\frac{\prod_{k=1}^N M_k}{\sqrt{(N+1)!}}.
\]
This proves the product bound. The arithmetic-geometric mean inequality gives $S_N\ge N(\prod_{k=1}^N M_k)^{1/N}$, and Stirling's formula gives the stated asymptotic.
\end{proof}

\section{Fibonacci rotations}
\label{sec:fibonacci}

Let $F_0=0$, $F_1=1$ and $F_{k+1}=F_k+F_{k-1}$. Fix $k\ge4$ and put $\beta_k=F_{k-1}/F_k$. With $e(t)=\exp(2\pi it)$ for $t\in\RZ$, the points $e(r\beta_k)$, $0\le r<F_k$, run through the $F_k$th roots of unity.

Write $f(t)=\log|1-e(t)|=\log|2\sin(\pi t)|$, with $f(0)=-\infty$. Thus $f(t-x)=\log|e(t)-e(x)|$. Integrating $f(2t)=f(t)+f(t+1/2)$ gives $\int_0^1 f(t)\dd t=0$. For $0\le s<F_k$ put $L_s=\sum_{r=1}^s\log|2\sin(\pi r\beta_k)|$, with $L_0=0$, and read subscripts on $L$ modulo $F_k$. Factoring $1+z+\cdots+z^{F_k-1}$ and setting $z=1$ gives $L_{F_k-1}=\log F_k$. Reflecting $r$ to $F_k-r$ gives
\begin{equation}\label{eq:reflection}
 L_s+L_{F_k-1-s}=\log F_k,\qquad
 \frac{1}{F_k}\sum_{s=0}^{F_k-1}L_s=\tfrac12\log F_k.
\end{equation}

Grepstad, Kaltenb\"ock and Neum\"uller~\cite{gkn} proved that
\[
 \inf_{s\ge1}\prod_{r=1}^s |2\sin(\pi r\alpha)|>0,
 \qquad \alpha=(\sqrt5-1)/2.
\]
The number $\beta_k$ is a convergent to $\alpha$, whose partial quotients are bounded. By Aistleitner and Borda~\cite[Proposition~3]{ab}, replacing $\alpha$ by $\beta_k$ in this product changes its logarithm by $O(1)$ uniformly for $1\le s<F_k$. Hence $L_s\ge -C$ for an absolute constant $C$.

\begin{lemma}\label{lem:shift}
For integers $s,h$ with $0\le h\le F_k$ and any $|u|\le 1/F_k$,
\begin{equation}\label{eq:shift}
 \sum_{r=1}^h f\bigl((s+r)\beta_k+u\bigr)\le L_{s+h}-L_s+O(1).
\end{equation}
\end{lemma}

\begin{proof}
By~\cite[eq.~(24)]{ab}, $\bigl|\sum_{r=1}^s\cot(\pi r\beta_k)\bigr|\ll F_k$ for $0\le s<F_k$. Subtraction gives the same bound on any interval of integers $I\subset[1,F_k-1]$. Each $r\beta_k$, $r\in I$, is at least $1/F_k$ from an integer. Concavity of $f$ between consecutive integers gives
\[
 \sum_{r\in I}\bigl(f(r\beta_k+u)-f(r\beta_k)\bigr)
 \le \pi u\sum_{r\in I}\cot(\pi r\beta_k)\ll1.
\]
This proves~\eqref{eq:shift} when $s+1,\ldots,s+h$ avoid zero modulo $F_k$. If they include zero, apply this estimate to the two intervals of nonzero residues. Their unshifted sum is $L_{s+h}-L_s+\log F_k$, and the term at zero satisfies $f(u)\le\log(2\pi/F_k)$.
\end{proof}

\begin{lemma}\label{lem:polygon}
There is an absolute constant $C$ such that, given any finite subset of $\T$, one can choose $F_k$ distinct roots of unity $e(b_1),\ldots,e(b_{F_k})$ outside it for which
\begin{equation}\label{eq:polygon}
 \max_{z\in\T}
 \prod_{\ell=1}^{F_k}|z-e(b_\ell)|
 \prod_{r=0}^{h-1}|z-e(u+r\beta_k)|
 \le C\sqrt{F_k}
 \qquad \bigl(0\le h\le F_k,\quad |u|\le 1/(2F_k)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Fix $z=e(t)$ and choose $0\le s<F_k$ so that $s\beta_k$ is within $1/(2F_k)$ of $t$ modulo one. Then $t-u$ lies within $1/F_k$ of $s\beta_k$. For the forward angles $u+r\beta_k$ and the backward angles $u-r\beta_k$, respectively,~\eqref{eq:shift} gives
\begin{align*}
 \sum_{r=0}^{h-1} f(t-u-r\beta_k)&\le L_s-L_{s-h}+O(1)\le L_s+O(1),\\
 \sum_{r=1}^h f(t-u+r\beta_k)&\le L_{s+h}-L_s+O(1).
\end{align*}
The forward estimate uses $L_{s-h}\ge-C$. Average the backward estimate uniformly over $h=0,\ldots,F_k-1$ and $|u|\le1/(2F_k)$. At $u=0$ the backward order reaches $r\beta_k$ at step $F_k-r$, so this angle occurs in exactly $r$ of the lists. Its average mass $r/F_k$ spreads over the interval of width $1/F_k$ centered there as $u$ varies, giving density $r$. Let $\mu$ have density $r+(F_k+1)/2$ on this interval for $0\le r<F_k$. Its mass is $F_k$, and the added constant contributes zero to the integral of $f(t-x)$. Since the mean of $L_{s+h}$ is $\tfrac12\log F_k$ by~\eqref{eq:reflection}, the averaged inequality is
\begin{equation}\label{eq:backward}
 \int f(t-x)\dd\mu(x)\le\tfrac12\log F_k-L_s+O(1).
\end{equation}

Starting at a rational angle, divide one period into $F_k$ consecutive intervals $J_\ell$ of $\mu$-mass one. In real coordinates on this period take their centers of mass $b_\ell=\int_{J_\ell}x\dd\mu(x)$. We claim
\begin{equation}\label{eq:centers}
 \sum_{\ell=1}^{F_k} f(t-b_\ell)\le\int f(t-x)\dd\mu(x)+O(1).
\end{equation}
The density lies between $F_k/2$ and $3F_k/2$, so $|J_\ell|\asymp1/F_k$. For an interval at circular distance between $m/F_k$ and $(m+1)/F_k$ from $t$, $m\ge1$, Taylor expansion about $b_\ell$ gives error $O(m^{-2})$. The linear term integrates to zero and $|f''(t-x)|\ll F_k^2/m^2$ there. Only $O(1)$ intervals occur for each $m$. On the $O(1)$ nearer intervals, $f(t-b_\ell)\le-\log F_k+O(1)$ and $\int_{J_\ell}f(t-x)\dd\mu(x)\ge-\log F_k-O(1)$, since the density is $O(F_k)$ and $F_k\int_0^{1/F_k}|\log(F_k y)|\dd y=1$. Summing proves~\eqref{eq:centers}. The initial angles therefore contribute at most $\tfrac12\log F_k-L_s+O(1)$ by~\eqref{eq:backward}. Adding the forward sum and exponentiating proves~\eqref{eq:polygon}.

Rational breakpoints and density values give rational endpoints and centers. Each center lies inside its interval. As the starting angle makes one turn, every endpoint moves strictly forward through one turn. So does each center, since mass lost on the left is replaced by equal mass farther right. Thus a finite forbidden set rules out only finitely many starting angles. Take the first permissible one in $1/2,1/3,\ldots$.
\end{proof}

\section{Proof of the upper bound}
\label{sec:upper}

We construct a sequence at each integer level $j\ge3$ and use the one at level three. At level $j$ choose $k$ so that $F_k\le j<F_{k+1}$. Begin with the points $e(b_1),\ldots,e(b_{F_k})$ of Lemma~\ref{lem:polygon} in interval order. At level three the forbidden set is empty. For level $j+1$, forbid the $F_k$th powers of all initial and forbidden points at level $j$.

After the initial list at level $j$, append all the $F_k$th roots of each successive point of the sequence at level $j+1$. For a point $e(\theta)$ with $-1/2\le\theta<1/2$, use the order
\[
 e\!\left(\frac{\theta+rF_{k-1}}{F_k}\right),\qquad 0\le r<F_k.
\]
An entry beyond the initial list uses a strictly smaller index at the next level, so every entry is a root of unity determined in finitely many steps. Each point in an initial list contributes all its successive roots once, and distinct points in that list have disjoint sets of roots. A coincidence between entries from different initial levels would, on taking powers up to the later level, put a forbidden point in its initial list. Thus the sequence at level three has distinct entries.

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Write $M_n^{(j)}$ for $M_n$ of the sequence at level $j$, with $M_0^{(j)}=1$. For $n\ge F_k$, write $n=(m+1)F_k+h$, $0\le h<F_k$. Let $\xi_1,\xi_2,\ldots$ be the points at level $j+1$. The $m$ complete sets of roots contribute $\prod_{\ell=1}^m(z^{F_k}-\xi_\ell)$, of norm $M_m^{(j+1)}$ on $\T$. For the initial $F_k$ points and the first $h$ roots of $\xi_{m+1}=e(\theta)$,~\eqref{eq:polygon} applies with $u=\theta/F_k$. Hence
\[
 M_n^{(j)}\le C\sqrt{F_k}\,M_m^{(j+1)},\qquad
 \frac{M_n^{(j)}}{\sqrt{n+1}}\le C\,\frac{M_m^{(j+1)}}{\sqrt{m+1}}.
\]

Iterate from level three to the first level $J$ where the remaining prefix lies in the initial list. Its norm is at most $2^J$, since that list has at most $J$ points. At each preceding level, $(n+1)/(m+1)\ge F_k>j/2$ since $j<F_{k+1}<2F_k$. Multiplying gives
\[
 M_n^{(3)}\le\sqrt{n+1}\,C^{J-3}2^J,\qquad
 n+1\ge\prod_{j=3}^{J-1}\frac{j}{2}.
\]
Taking logarithms gives $J\log J\ll\log(n+1)$ for large $J$, so $J=O(\log n/\log\log n)$. Substituting this estimate for $J$ gives the stated bound for $M_n=M_n^{(3)}$, on increasing the constant for small $n$. Summing $M_n\ll_\varepsilon n^{1/2+\varepsilon}$ gives $S_N\ll_\varepsilon N^{3/2+\varepsilon}$ for every $\varepsilon>0$.
\end{proof}

\end{document}